\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz,pgfplots}
\pgfplotsset{compat=1.16}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}\newcommand{\CC}{\mathbb C}\newcommand{\F}{\mathbb F}
\newcommand{\Hk}{\mathcal H}\newcommand{\tr}{\operatorname{tr}}\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\e}{\rangle}\newcommand{\m}[1]{\mathsf m(#1)}
\title[The tone between eight and nine]{The tone between eight and nine:\\ Fourier analysis and the Okubo algebra}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
A function on a group is a chord, and its Fourier series lists the notes. In this work we ask on which commutative groups the functions can be multiplied so that the product does not depend on the choice of an origin and the norm of a product is the product of the norms. The answer is short. If all functions are allowed, the group has two, four or eight elements, the exponent is two, and the octonions live on the eight vertices of a cube. If the constant note is silent, the group has three or nine elements, the exponent is three, and the Okubo algebra lives on a square of nine points. No other compact commutative group is possible, and in particular there is no such product on the Fourier series of the circle. We then follow the nine notes from the finite square to the complex projective plane, where the harmonics of degree $k$ are $(k+1)^3$. The three numbers $1,-1,0$ that define the Okubo product reappear as the traces of a translation on these harmonics, and they tell how many observations are needed to reconstruct a function. Finally, we give an elementary proof of a known fact, i.e., that the nine points and the twelve lines of the square average exactly all functions up to degree three when points and lines have weights in the ratio of eight to nine, and we read it in terms of the Okubo algebra. This gives a simple recipe for measuring a three-level quantum system, whose statistical error is the same for all pure states.
\end{abstract}
\maketitle

\section{Introduction}
Eight and nine are neighbours, and music noticed it before algebra did. If two strings have lengths in the ratio $9:8$ they sound a \emph{whole tone} apart, the interval left over when a fourth is taken from a fifth. In the fourteenth century the composer Philippe de Vitry called \emph{harmonic} the numbers that are products of powers of two and three, and asked which of them are consecutive. The pairs $1,2$ and $2,3$ and $3,4$ and $8,9$ give the octave, the fifth, the fourth and the tone. In 1342 Levi ben Gerson proved that there are no others \cite{Pe}.

In this work we meet the same two numbers in a different place. There are two very symmetric ways of multiplying vectors in dimension eight so that lengths are multiplied. One is given by the octonions, which have a unit. The other is the \emph{Okubo algebra}, which has none: it was found by Okubo inside the matrices of $\mathrm{SU}(3)$ \cite{Ok}, and its product is less known, albeit equally rigid. We claim that the difference between them is, in essence, the difference between
\begin{equation}\label{89} 8=2^3\qquad\text{and}\qquad 8=3^2-1 . \end{equation}
The octonions are the functions on a group with eight elements. The Okubo algebra consists of the functions on a group with nine elements in which one note, the constant one, is silent.

The language in which this becomes a theorem is Fourier analysis. The idea of Pontryagin duality is that a commutative group $G$ has a companion $\widehat G$, whose elements are the pure oscillations on $G$. A function can be told by its values, i.e., by points, or by its coefficients, i.e., by notes. A product of functions that treats all the points in the same way becomes very simple when it is told by notes: two notes sound together, and what is heard is one single note, with some intensity. It is then natural to ask when such a product respects the energy of the sound. Theorem~\ref{two} says that this happens in five cases only, which are collected in Table~\ref{tab}.

\begin{table}[h]\small
\begin{tabular}{@{}lccccc@{}}\toprule
group of points & $\Z_2$ & $\Z_2^2$ & $\Z_2^3$ & $\Z_3$ & $\Z_3^2$\\\midrule
number of points & 2 & 4 & 8 & 3 & 9\\
picture & segment & square & cube & triangle & square of nine\\
the constant note & sounds & sounds & sounds & is silent & is silent\\
dimension & 2 & 4 & 8 & 2 & 8\\
the model algebra & $\CC$ & quaternions & octonions & $\bar z\bar w$ on $\CC$ & Okubo\\
its unit & yes & yes & yes & no & no\\\bottomrule
\end{tabular}\medskip
\caption{\emph{Synoptic table of the five cases of Theorem~\ref{two}. The constant note is the unit of the algebra: where it is silent, there is no unit.}}\label{tab}
\end{table}

In Sec.~2 we recall Fourier analysis on a commutative group, with no prerequisites, and prove the theorem. In Sec.~3 we listen to the nine notes of the Okubo algebra and compute some products by hand. In Sec.~4 we leave commutative groups: the role of the circle is taken by the complex projective plane, whose harmonics are counted by the cubes $1,8,27,64,\dots$, and the nine points become a tool to reconstruct and to average functions, and finally to measure a three-level system. In Sec.~5 we say what was known and how the results were checked.

\section{Two scales}
\subsection{Points and notes} Let $G$ be a compact commutative group, such as the circle or a finite group. A \emph{character} is a continuous function $\chi:G\to\CC$ with $|\chi|=1$ and $\chi(p+q)=\chi(p)\chi(q)$. The product of two characters is a character, so they form a group $\widehat G$, the \emph{dual} of $G$. We write it additively and denote by $\chi_a$ the character with label $a$. Thus
\begin{equation}\label{char} \chi_a\chi_b=\chi_{a+b},\qquad\chi_0=1,\qquad\chi_{-a}=\overline{\chi_a} . \end{equation}
On the circle the characters are $e^{in\theta}$ with $n\in\Z$, the harmonics of a vibrating string, and the dual of the circle is $\Z$. On the group $\Z_3$ of three points there are three characters, $1$, $\omega^p$ and $\omega^{-p}$, where $\omega=e^{2\pi i/3}$. On the vertices of the cube $\Z_2^3$ the characters have only the values $\pm1$, and there are eight of them. For finite groups $\widehat G$ is isomorphic to $G$, but not in a canonical way. What is canonical is that the dual of $\widehat G$ is again $G$, so that we may start from either side.

We denote by $\m{f}$ the mean value of $f$, with respect to the invariant measure of total mass one, and we set
\begin{equation} (f|g)=\m{fg},\qquad \|f\|^2=\m{f^2}\ \text{ for $f$ real.} \end{equation}
The pairing is bilinear and not Hermitian. It satisfies $(\chi_a|\chi_b)=1$ if $a+b=0$, and $(\chi_a|\chi_b)=0$ otherwise. A finite combination $f=\sum\hat f(a)\chi_a$ is called a trigonometric polynomial. Let $V_G$ be the space of the real ones, and let $V_G^0$ be the subspace of those with $\m f=0$, i.e., in which the note $\chi_0$ is silent. If $G$ is finite these are all the real functions, respectively all the real functions whose values have sum zero.

\subsection{Products without an origin} The translations $(T_sf)(p)=f(p+s)$ act on both spaces. We are interested in the bilinear products that do not see where the origin of $G$ is, in the sense that
\begin{equation}\label{equi} T_sf*T_sg=T_s(f*g)\qquad\text{for all }s\in G . \end{equation}
Since $T_s\chi_a=\chi_a(s)\chi_a$, the product $\chi_a*\chi_b$ is multiplied by $\chi_{a+b}(s)$ under $T_s$, therefore it is a multiple of $\chi_{a+b}$. The products \eqref{equi} are thus exactly those of the form
\begin{equation}\label{c} \chi_a*\chi_b=c(a,b)\,\chi_{a+b},\qquad c(-a,-b)=\overline{c(a,b)} , \end{equation}
where the second condition says that real functions have a real product. If the constant note is silent, then $a,b\ne0$ and we have $\chi_a*\chi_{-a}=0$, because there is no note of label zero. For $c=1$ we find the ordinary product of functions, that on the side of the notes is the product of the group algebra of $\widehat G$. In general \eqref{c} is an ordinary product in which every pair of notes has been given its own weight.

We say that $*$ \emph{composes} if there is a constant $\lambda>0$ such that
\begin{equation}\label{comp} \|f*g\|=\lambda\,\|f\|\,\|g\|\qquad\text{for all }f,g . \end{equation}
We assume neither a unit nor associativity or any substitute of it. Before the general result, let us see two examples that can be computed by hand.

\emph{Two points.} A function on $\Z_2$ is $f=x+y\chi$ with $\chi=\pm1$ on the two points. With $\chi*\chi=-1$ instead of $+1$ we get the complex numbers, and $\|f\|^2=x^2+y^2$. A single sign turns the ordinary product into one that composes.

\emph{Three points.} Take three numbers with sum zero, and similarly another three. \emph{Multiply them position by position, then subtract the mean.} For instance
\begin{equation}\label{three} (1,-1,0)*(1,1,-2)=(1,-1,0) , \end{equation}
since the mean of the products $1,-1,0$ is already zero. The sums of the squares are $2$, $6$ and $2$, and here is the surprise: for all such triples the sum of the squares of $f*g$ is one sixth of the product of the other two. Indeed, for the two notes $\chi=\omega^p$ and $\bar\chi$ this product reads
\begin{equation}\label{para} \chi*\chi=\bar\chi,\qquad\bar\chi*\bar\chi=\chi,\qquad\chi*\bar\chi=0 , \end{equation}
so that writing $f=z\chi+\bar z\bar\chi$ it is nothing but $(z,w)\mapsto\overline{zw}$, and moduli are multiplied. No sign is needed here: it is enough to silence the constant note, that the ordinary product would let us hear.

\subsection{Which groups are possible}
\begin{thm}\label{two} Let $G$ be a compact commutative group with more than one element.
\begin{enumerate}
\item The space $V_G$ of all real trigonometric polynomials has a translation invariant product that composes if and only if $G$ is $\Z_2$, $\Z_2^2$ or $\Z_2^3$.
\item The space $V_G^0$ of those with mean zero has one if and only if $G$ is $\Z_3$ or $\Z_3^2$.
\end{enumerate}\end{thm}
It is worth noting that the exponents two and three are not assumed, but found. In particular the circle is excluded in both cases: there is no composition on the Fourier series of a vibrating string.
\begin{proof} We may suppose $\lambda=1$. Replacing $f$ by $f+f'$ and $g$ by $g+g'$ in the square of \eqref{comp} we obtain the identity
\begin{equation}\label{pol} (f*g\,|\,f'*g')+(f*g'\,|\,f'*g)=2\,(f|f')\,(g|g') , \end{equation}
which extends to complex functions and can be tested on the notes. The first consequence is that in $V_G$ also $\chi_a*\chi_{-a}=0$ if $2a\neq0$: indeed $f=f'=\chi_a$ and $g=g'=\chi_{-a}$ in \eqref{pol} give $c(a,-a)^2=0$.

\emph{Real and complex notes do not mix.} Suppose that there are two notes with $2t=0$ and $2a\ne0$. From $f=\chi_a$, $f'=\chi_{-a}$ and $g=g'=\chi_t$ we get $c(a,t)\,c(-a,t)=1$, and in the same way $c(t,a)\,c(t,-a)=1$. On the other hand, with $f=\chi_a$, $g=\chi_t$, $f'=\chi_t$, $g'=\chi_{-a}$ the right-hand side of \eqref{pol} vanishes, and so does $\chi_a*\chi_{-a}$, whence $c(a,t)\,c(t,-a)=0$. This is absurd.

\emph{All notes.} In $V_G$ the note $t=0$ is always present, thus $2a=0$ for every $a\in\widehat G$. If $\widehat G$ had more than eight elements it would contain a subgroup $\Z_2^4$, whose notes would span a subspace of dimension $16$ closed under the product. By the theorem of Hurwitz, a product with \eqref{comp} exists only in dimensions $1$, $2$, $4$ and $8$ \cite{Hu,Ka}. Hence $\widehat G$, and with it $G$, is $\Z_2^k$ with $k\le3$. Conversely the complex numbers, the quaternions and the octonions have a basis of $2^k$ elements labelled by $\Z_2^k$, in which the product is \eqref{c} with $c=\pm1$ \cite{AM}.

\emph{Mean zero.} If $2t=0$ with $t\ne0$ then $\chi_t*\chi_t$ vanishes, as its label is zero, while $\|\chi_t\|=1$. So all notes are complex, and \eqref{pol} gives the following three rules. For all $a,b\ne0$
\begin{equation}\label{r1} |c(a,b)|^2+|c(a,-b)|^2=2 ,\qquad\text{in particular } |c(a,a)|^2=2 ; \end{equation}
moreover
\begin{equation}\label{r2} c(a,b)\,c(a,d)=0\quad\text{if }\ b+d=-2a , \end{equation}
and the mirror images of both, with the arguments of $c$ exchanged. The first rule comes from $f=\chi_a$, $f'=\chi_{-a}$, $g=\chi_b$, $g'=\chi_{-b}$, and the second from $f=f'=\chi_a$.

Suppose now that $3a\neq0$ for some $a$. By \eqref{r1} $c(a,a)\ne0$, then \eqref{r2} gives $c(a,-3a)=0$, and again \eqref{r1} gives $c(a,3a)\ne0$. If $5a\ne0$, we make one more step. Since $c(a,3a)\ne0$, by \eqref{r2} $c(a,-5a)=0$, and by \eqref{r1} $c(a,5a)\neq0$. We now use \eqref{pol} with $f=\chi_a$, $g=\chi_{5a}$ and $f'=g'=\chi_{-3a}$. The right-hand side vanishes, because $a-3a\ne0$, and so does the second term on the left, which contains $c(a,-3a)$. We are left with $c(a,5a)\,c(-3a,-3a)=0$, against \eqref{r1}. If instead $5a=0$, we have found that $c(a,2a)=c(a,-3a)=0$ and $c(a,3a)\ne0$ for all $a$ of order five. The mirror rules give also $c(2b,b)=0$, and for $b=3a$ this says $c(a,3a)=0$, a contradiction.

Therefore $3a=0$ for every note. Any finite subgroup $\Z_3^m$ of $\widehat G$ spans a subspace of dimension $3^m-1$ closed under the product. By the theorem of Hurwitz this must be a power of two, and by the theorem of Levi ben Gerson $m\le2$. Conversely \eqref{para} gives a product for $\Z_3$, and the one for $\Z_3^2$ is the subject of the next section. \end{proof}

A theorem on harmonic numbers has thus come back to harmonics. The proof also shows where the number three comes from. A note $a$ always resonates with itself, and by \eqref{r2} it is then forced to be mute with $-3a$. The only way to escape the chain of consequences is that $-3a$ does not exist, i.e., that it is the silent note.

\begin{figure}[h]
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small},n/.style={circle,fill=black,inner sep=1.9pt}]
\begin{scope}
\foreach\x in{0,1.5}\foreach\y in{0,1.5}{\draw[gray](\x,\y)--++(.65,.5);}
\foreach\d/\q in{0/0,.65/.5}{\draw[gray](\d,\q)rectangle++(1.5,1.5);
\foreach\x in{0,1.5}\foreach\y in{0,1.5}{\node[n] at(\x+\d,\y+\q){};}}
\node[below left] at(0,0){$0$};
\node at(1.07,-.8){octonions: eight notes, all sounding};
\end{scope}
\begin{scope}[xshift=6.6cm]
\foreach\i in{0,1,2}{\draw[gray](0,\i)--(2,\i);\draw[gray](\i,0)--(\i,2);}
\foreach\x in{0,1,2}\foreach\y in{0,1,2}{\node[n] at(\x,\y){};}
\node[circle,draw,fill=white,inner sep=2.6pt] at(1,1){};
\node[above right] at(1,1){$0$};
\node at(1,-.8){Okubo: nine notes, one silent};
\end{scope}
\end{tikzpicture}
\caption{\emph{The two duals of dimension eight. On the left the notes are $\widehat G=\Z_2^3$, on the right $\widehat G=\Z_3^2$, with labels $-1,0,1$ in each direction. Opposite notes are complex conjugates.}}\label{fig}
\end{figure}

\section{Nine notes, one silent}
\subsection{The rule} On $\Z_3^2$ we write $p=(p_1,p_2)$ for the points, $a=(a_1,a_2)$ for the notes and
\begin{equation}\label{chi} \chi_a(p)=\omega^{a_1p_1+a_2p_2},\qquad\det(a,b)=a_1b_2-a_2b_1\in\F_3 . \end{equation}
Let $c(0)=1$, $c(1)=-1$ and $c(2)=0$. The product that we need is
\begin{equation}\label{okn} \chi_a*\chi_b=\begin{cases}c(\det(a,b))\,\chi_{a+b}&a+b\ne0,\\0&a+b=0.\end{cases} \end{equation}
In words, two aligned notes behave as in the ordinary product, while two independent ones either change sign or are mute, according to their orientation. The reason why it composes is hidden in the $3\times3$ matrices. Let $X$ and $Z$ be the \emph{shift} and the \emph{clock}
\begin{equation} X|k\e=|k+1\e,\qquad Z|k\e=\omega^k|k\e,\qquad ZX=\omega XZ , \end{equation}
and let $W_a=\omega^{2a_1a_2}X^{a_1}Z^{a_2}$. These nine matrices satisfy
\begin{equation}\label{weyl} W_aW_b=\omega^{\det(a,b)}\,W_{a+b},\qquad W_a^\dagger=W_{-a} , \end{equation}
so they are the characters of $\Z_3^2$ multiplied with a phase. The \emph{Okubo product} of two traceless Hermitian matrices is \cite{Ok,KMRT}
\begin{equation}\label{ok} x*y=\mu\,xy+\bar\mu\,yx-\tfrac13\tr(xy),\qquad\mu=\tfrac12+\tfrac i{2\sqrt3}=\tfrac1{\sqrt3}\,e^{i\pi/6} , \end{equation}
and it composes for the norm $n(x)=\frac16\tr(x^2)$. Moreover it is \emph{associative with respect to the norm}, i.e.\ $\tr((x*y)z)=\tr(x(y*z))$. By \eqref{weyl} the product $W_a*W_b$ is $W_{a+b}$ times
\begin{equation}\label{cos} \mu\,\omega^d+\bar\mu\,\omega^{-d}=\tfrac2{\sqrt3}\cos\Big(\frac\pi6+\frac{2\pi d}3\Big)=1,-1,0\qquad\text{for } d=\det(a,b)=0,1,2 , \end{equation}
when $a+b\ne0$, and it vanishes when $a+b=0$, because then $\mu+\bar\mu=1$ is compensated by the trace. This is \eqref{okn}, and real functions correspond to Hermitian matrices. The Okubo algebra is therefore an algebra of functions on nine points. The next result says that it is the only one with an associative norm.

\begin{thm}\label{uni} Let $*$ be a translation invariant product on the functions with mean zero on $\Z_3^2$ that composes, and suppose that $(f*g|h)=(f|g*h)$. Then the algebra is isomorphic to the compact Okubo algebra. Up to a rescaling of the product, a change of basis of $\Z_3^2$ and a phase for each note, the product is \eqref{okn}.\end{thm}
\begin{proof} After rescaling $\lambda=1/\sqrt2$, and $n(f)=\frac12\|f\|^2$ satisfies $n(f*g)=n(f)n(g)$. We have a \emph{symmetric composition} of dimension eight with positive norm, and there are only two of them, the para-octonions $\bar x\bar y$ and the compact Okubo algebra \cite{KMRT}. The translations are automorphisms. An automorphism of the para-octonions fixes the paraunit, which is a nonzero vector. But a function fixed by all translations is constant, and here the only constant is zero. So the algebra is the one of \eqref{ok}.

Its automorphisms are the conjugations by unitary matrices, hence the translations by two generators of $\Z_3^2$ are conjugations by $U_1$ and $U_2$ with $U_1U_2=\zeta U_2U_1$, and $\zeta^3=1$ by taking determinants. If $\zeta=1$ the two matrices have a common basis of eigenvectors, and the traceless diagonal matrices in this basis would be fixed, which is again impossible. Therefore $\zeta\ne1$. The matrices $U_i^3$ are then scalar and may be normalised to $1$, and in a basis of eigenvectors of $U_2$ the matrix $U_1$ permutes the axes cyclically. Up to a unitary change of basis and the choice of the generators these are the clock and the shift. The matrices on which the two conjugations act by scalars are the multiples of the $W_a$, thus the isomorphism sends each $\chi_a$ to a multiple $u_aW_{a'}$ with $|u_a|=1$, where $a\mapsto a'$ is linear, and \eqref{okn} follows from \eqref{cos}.\end{proof}
The argument may be told in one sentence: an algebra with a preferred element cannot be spread evenly over nine points. For the octonions the situation is the opposite, since the constant function is the unit.

\subsection{Rows, columns and diagonals} The rule \eqref{okn} can be used without any knowledge of matrices. Let $f$ and $g$ be the real parts of the notes $(1,0)$ and $(0,1)$, multiplied by two. As functions on the nine points they are
\begin{equation}\label{rc} f=\chi_{(1,0)}+\chi_{(-1,0)}=\begin{array}{|rrr|}\hline2&2&2\\-1&-1&-1\\-1&-1&-1\\\hline\end{array}\;,\qquad g=\chi_{(0,1)}+\chi_{(0,-1)}=\begin{array}{|rrr|}\hline2&-1&-1\\2&-1&-1\\2&-1&-1\\\hline\end{array}\;. \end{equation}
Each of them is an idempotent: by \eqref{okn} the square of $f$ is $\chi_{(2,0)}+\chi_{(-2,0)}$, which is $f$ again as $2=-1$. In the product $f*g$ there are four pairs of notes, two of which have determinant $1$ and two $-1=2$. The latter are mute, the former change sign. What remains is
\begin{equation}\label{diag} f*g=-\;\begin{array}{|rrr|}\hline2&-1&-1\\-1&-1&2\\-1&2&-1\\\hline\end{array}\;,\qquad g*f=-\;\begin{array}{|rrr|}\hline2&-1&-1\\-1&2&-1\\-1&-1&2\\\hline\end{array}\;. \end{equation}
\emph{Rows times columns give one family of diagonals, columns times rows give the other.} In the ordinary product $fg$ both families sound at the same time, in equal measure. The Okubo product separates the chord, and it uses the order of the factors to decide which half is heard. The energy is correct, as all these functions have $\|\cdot\|^2=2$, and $\frac12\cdot2\cdot2=2$.

The four functions met here have the shape $3\,\mathbf 1_\ell-1$, where $\ell$ is a row, a column or one of the two families of diagonals. Translating them we find one idempotent for each of the twelve lines of the affine plane over $\F_3$. The other nine idempotents that we will need in Sec.~4 are instead attached to the points.

\subsection{The same rule on the other side} Pontryagin duality exchanges points and notes, and we may ask how the product looks on the points. For three points let $[pqr]=\det(q-p,r-p)\in\F_3$ be the \emph{area} of the triangle. Then
\begin{equation}\label{area} (f*g)(r)=\frac19\sum_{p,q}c([prq])\,f(p)\,g(q)-\m{fg} . \end{equation}
This is the \emph{product of the areas} of \cite{C1}, with the triangles traversed in the opposite sense. There it was shown that the same nine points carry the integral structure of the lattice $E_8$, and that the Fourier transform exchanges \eqref{area} with \eqref{okn}. The three numbers $1,-1,0$ are thus the same on the two sides. While the ordinary product is local on the points and spread on the notes, the Okubo product has the same form in both descriptions. In this sense it is \emph{self-dual}, as the group on which it lives.

\section{The harmonics of the projective plane}
\subsection{From nine points to a continuum} The Okubo algebra has also a continuous symmetry, since the conjugations by all of $\mathrm{SU}(3)$ respect \eqref{ok}. This group is not commutative, and characters are not enough. In their place one has irreducible representations, by the theorem of Peter and Weyl. The space on which they become visible is the set of idempotents
\begin{equation}\label{pure} e_\psi=3\,\psi\psi^\dagger-1,\qquad\psi\in\CC^3,\ |\psi|=1 , \end{equation}
that is the complex projective plane $\CC P^2$, or the set of pure states of a three-level system. Let $\mathcal F_K$ be the space of the functions on $\CC P^2$ that are polynomials of degree at most $K$ in the entries of $\psi\psi^\dagger$, and let $\Hk_k$ be the part of $\mathcal F_k$ orthogonal to $\mathcal F_{k-1}$. The spaces $\Hk_k$ are the \emph{harmonics} of $\CC P^2$. They are the analogue of the pairs $e^{\pm ik\theta}$ on the circle, and
\begin{equation}\label{dims} \dim\Hk_k=(k+1)^3,\qquad\dim\mathcal F_K=\binom{K+2}2^2 . \end{equation}
It was shown in \cite{C2} that they are also the restrictions of the polynomials $h$ such that $h(x+y)$ is harmonic on every line of the Okubo plane, and that $h$ is determined by the restriction. Here we use the elementary fact that $\mathcal F_K$ is isomorphic to $\Sym^K\otimes\overline{\Sym^K}$, where $\Sym^K$ is the space of homogeneous polynomials of degree $K$ in three variables.

The clock and the shift act by conjugation on all this, so that the group $\Z_3^2$ of translations acts on $\CC P^2$ and on each $\Hk_k$. For $k=1$ we have the eight linear functions, which are a copy of the algebra itself and contain every note once, except the silent one. What happens with the higher harmonics?

\begin{thm}\label{count} Every translation different from the identity has on $\Hk_k$ the trace
\begin{equation}\label{tr} 1,\,-1,\,0,\,1,\,-1,\,0,\dots\qquad k=0,1,2,3,4,5,\dots \end{equation}
that is $c(k)$, with $k$ taken modulo three. Hence in $\Hk_k$ the constant note appears $\frac19\big((k+1)^3+8c(k)\big)$ times, and each of the other eight appears $\frac19\big((k+1)^3-c(k)\big)$ times.\end{thm}
\begin{proof} A translation different from the identity is the conjugation by some $W_a$ with $a\neq0$, whose eigenvalues are $1,\omega,\omega^2$. The traces on the spaces $\Sym^K$ have the generating function
\begin{equation}\label{gen} \sum_K\tr(W_a|\Sym^K)\,t^K=\frac1{(1-t)(1-\omega t)(1-\omega^2t)}=\frac1{1-t^3} , \end{equation}
therefore the trace on $\mathcal F_K$, which is the squared modulus of the one on $\Sym^K$, is $1$ if $3$ divides $K$ and $0$ otherwise. The trace on $\Hk_k$ is the difference between those on $\mathcal F_k$ and $\mathcal F_{k-1}$, and it is $1$, $-1$, $0$ for $k\equiv0,1,2$. The multiplicities follow from the orthogonality of the characters of a group with nine elements.\end{proof}
The rule that multiplies the notes in the finite world is thus the rule that counts them in the continuous one. This is quite unexpected, although once it is seen it can be checked in one line: \eqref{cos} and \eqref{tr} are both the sequence
\begin{equation} c(k)=\frac{\sin\frac{2\pi(k+1)}3}{\sin\frac{2\pi}3},\qquad\sum_{k\ge0}c(k)\,t^k=\frac1{1+t+t^2} . \end{equation}
For $\Hk_1$, $\Hk_2$ and $\Hk_3$ the constant note appears $0$, $3$ and $8$ times, and each of the others $1$, $3$ and $7$ times. We do not have a conceptual reason for this coincidence between a structure constant and a trace.

\subsection{How many observations are needed} A periodic signal with harmonics up to degree $K$ is determined by $2K+1$ equally spaced samples. This is what makes digital music possible. We ask the same question on $\CC P^2$, where equally spaced points are replaced by the orbits of $\Z_3^2$, i.e., by the nine states $W_a\psi$ obtained from a single one. Let $m_K$ be the largest number of times that a note appears in $\mathcal F_K$. Summing the traces above we get
\begin{equation}\label{mk} m_K=\Big(\frac{(K+1)(K+2)}6\Big)^2\ \text{ if }3\nmid K,\qquad m_K=\frac19\binom{K+2}2^2+\frac89\ \text{ if }3\mid K . \end{equation}
\begin{thm}\label{samp} A function in $\mathcal F_K$ is determined by its values on $r$ generic orbits of $\Z_3^2$ if $r\ge m_K$, and never if $r<m_K$. If $3$ does not divide $K$, on $m_K$ generic orbits the values can also be prescribed arbitrarily. The numbers $m_K$ are $1,1,4,12,25,49,\dots$ for $K=0,1,2,3,4,5,\dots$\end{thm}
\begin{proof} Let $\mathcal F_K^a$ be the space of the functions in $\mathcal F_K$ that are multiplied by $\chi_a$ under translations. Such a function is known on an orbit as soon as it is known at one point. Taking the Fourier transform on each orbit, the problem splits into nine independent ones: to determine a function in $\mathcal F_K^a$ from its values at $r$ points $\psi_1,\dots,\psi_r$. If $r$ is smaller than $\dim\mathcal F_K^a$, there is a nonzero function that vanishes at all of them. If $r\ge\dim\mathcal F_K^a$, we choose the points one after the other, each time outside of the zeros of some function that vanishes at the previous ones, and the space of the undetermined functions goes down to zero. Hence the determinant that expresses this condition is not identically zero, and since $\CC P^2$ is irreducible as a real algebraic variety, it is nonzero for generic points, for the nine notes at the same time. If $3$ does not divide $K$ all traces on $\mathcal F_K$ vanish, every note appears exactly $m_K$ times, and the $9m_K$ values are as many as the unknowns.\end{proof}
Duality is also a practical advantage: instead of one linear system with $9m_K$ unknowns one solves nine systems with at most $m_K$ unknowns, as in the fast Fourier transform.

\emph{Degree one.} One orbit is enough. The best one is that of $\psi=\frac1{\sqrt2}(0,1,-1)$, whose nine states $\psi_p$ satisfy $|\psi_p^\dagger\psi_q|^2=\frac14$ for $p\neq q$, and form the well-known \emph{Hesse SIC} \cite{RBSC,St}. The reconstruction is explicit,
\begin{equation}\label{sic} f(\psi)=\sum_{p}f(\psi_p)\,\frac{4\,|\psi_p^\dagger\psi|^2-1}3\qquad\text{for } f\in\mathcal F_1 , \end{equation}
since both sides are in $\mathcal F_1$ and the coefficient of $f(\psi_p)$ is $1$ at $\psi_p$ and $0$ at the other eight states.

\emph{Degree two.} The space $\mathcal F_2$ has dimension $36$, and it describes for instance what can be observed on pairs of identical three-level systems in the same state. Four orbits are needed. One may take the four vectors
\begin{equation}\label{four} (0,1,-1),\qquad(2,1,i),\qquad(i,-i,1),\qquad(2,1,1), \end{equation}
normalised, and their translates. The $36$ values determine the $36$ coefficients, and the nine linear systems are of size $4\times4$.

\subsection{The points and the lines} Instead of the whole function we may ask only for its mean value. For the circle the mean of a few samples is exact up to a certain degree, and we look for an analogue that respects the geometry of the square. There are two natural families of idempotents in the Okubo algebra: the nine $e_p$ of the states $\psi_p$ of \eqref{sic}, one for each point, and the twelve $e_\ell$ of Sec.~3.2, one for each line. In terms of states the latter are the common eigenvectors of the $W_a$, namely
\begin{equation}\label{mub} (1,0,0),\ (0,1,0),\ (0,0,1)\qquad\text{and}\qquad\tfrac1{\sqrt3}(1,\omega^i,\omega^j),\quad i,j\in\F_3 , \end{equation}
which form four mutually unbiased bases. In \cite{C1} the two families are the points and the lines of the same affine plane.

The following design was found by Bilyk, Glazyrin, Matzke, Park and Vlasiuk as a union of nine equiangular lines and four mutually unbiased bases \cite{BGMPV}. We give a proof that uses only the symmetry of the square.

\begin{thm}[\cite{BGMPV}]\label{tone} For every function $f$ on $\CC P^2$ which is a polynomial of degree at most three,
\begin{equation}\label{89f} \int_{\CC P^2}f=\frac1{180}\Big(8\sum_{\text{points}}f(e_p)+9\sum_{\text{lines}}f(e_\ell)\Big) , \end{equation}
where the integral is the invariant one, with total mass one. No other weights, constant on the points and on the lines, have this property.\end{thm}
\begin{proof} The matrices whose conjugations preserve the set of the $W_a$, up to phases, act on the plane as the affine maps of determinant one. They form the \emph{Hessian group}, of order $216$, which permutes the points among themselves and the lines among themselves. The difference between the two sides of \eqref{89f}, with arbitrary weights of total mass one, is a linear functional on $\mathcal F_3$ invariant under the Hessian group. We count such functionals. The invariants in $\mathcal F_3=\Sym^3\otimes\overline{\Sym^3}$ are as many as the irreducible summands of $\Sym^3$, if these are pairwise non-isomorphic. By \eqref{gen} the translations have trace $1$ on the ten-dimensional space $\Sym^3$, therefore the constant note appears twice and the other eight once each,
\begin{equation}\label{pencil} 10=2+8 . \end{equation}
The first summand is spanned by $x^3+y^3+z^3$ and $xyz$, and it is the \emph{Hesse pencil} of cubic curves. It contains exactly four triangles, one for each direction in the square, and the Hessian group acts on them as the alternating group on four letters. If the summand were reducible, the group would act on the pencil through a commutative group, which is not the case. The second summand is irreducible because the eight notes are permuted transitively. There are thus two independent invariant functionals. One is the integral, and our difference, which vanishes on the constants, is a multiple of a single functional $\Lambda$.

It is enough to test one function on which $\Lambda\neq0$. Let $f(\psi)=|\psi_1|^6$, whose integral is $\frac1{10}$. Among the nine points $|\psi_1|^2$ is $0$ three times and $\frac12$ six times, while among the twelve lines it is $1$ once, $0$ twice and $\frac13$ nine times. The two sums are
\begin{equation}\label{sums} \sum_{\text{points}}f=\frac68=\frac34,\qquad\sum_{\text{lines}}f=1+\frac9{27}=\frac43 . \end{equation}
The means are $\frac1{12}$ and $\frac19$. Both are different from $\frac1{10}$, so that $\Lambda(f)\ne0$, and the only combination of total mass one with the correct value gives weight $\frac25$ to the nine points together and $\frac35$ to the twelve lines, that is $\frac2{45}=\frac8{180}$ to each point and $\frac1{20}=\frac9{180}$ to each line.\end{proof}
The verification on $f=|\psi_1|^6$ is worth repeating in integers: the points contribute $8\cdot\frac34=6$ and the lines $9\cdot\frac43=12$, and $\frac{18}{180}=\frac1{10}$. The points alone are too low, the lines alone too high, and they are in tune when their weights are a whole tone apart. At degree four the equality is lost.

In the language of quantum information, \eqref{89f} says that the $21$ states with these weights form a projective $3$-design. For the functions of \cite{C2} it becomes a mean value property: if $h$ is a polynomial of degree at most three such that $h(x+y)$ is harmonic on every line of the Okubo plane, then
\begin{equation}\label{mean} h(0)=\frac1{180}\Big(8\sum_{\text{points}}h(e_p)+9\sum_{\text{lines}}h(e_\ell)\Big) . \end{equation}
Indeed the homogeneous components of $h$ restrict to the harmonics $\Hk_k$, and those with $k\geq1$ have zero integral. An ordinary harmonic function is equal at the centre to its mean on a sphere, and here $21$ points are sufficient.

\subsection{A recipe for the laboratory}\label{sec:lab} A \emph{qutrit} is a quantum system with three levels, such as the spin of an atom of spin one. Its state is a Hermitian matrix $\rho\ge0$ with trace one, and we would like to know it from repeated measurements on identical copies. Formula \eqref{89f} suggests the following recipe.
\begin{enumerate}
\item For each copy, with probability $\frac25$ perform the measurement of the \emph{points}, which has the nine outcomes $\frac13\psi_p\psi_p^\dagger$. With probability $\frac35$ choose at random one of the four bases \eqref{mub} and measure in it: this is the measurement of the \emph{lines}.
\item Write down the idempotent $e$ of the point or of the line that has been obtained.
\item After $N$ copies, with outcomes $e_1,\dots,e_N$, estimate the state by
\begin{equation}\label{est} \hat\rho=\frac13\Big(1+\frac4N\sum_{i=1}^Ne_i\Big) . \end{equation}
\end{enumerate}
In words, the state is read from the mean of the Okubo idempotents that have been heard. Overall each point has the operator $\frac{2}{15}\psi_p\psi_p^\dagger$ and each line $\frac3{20}\psi_\ell\psi_\ell^\dagger$, that is three times the weights of \eqref{89f}, and they sum to the identity.

Let $O$ be an observable with trace zero. A single outcome $\psi$ gives the estimate $\hat o=\tr(O\hat\rho)=4\,\psi^\dagger O\psi$ of its mean value. The mean of $\hat o$ is an average of polynomials of degree two on $\CC P^2$, and the mean of $\hat o^2$ is one of degree three. By Theorem~\ref{tone} both are the same as if the outcomes were distributed over all of $\CC P^2$, and the invariant integrals are elementary.
\begin{prop}\label{rec} For the recipe above the estimate \eqref{est} is correct on average, and for every state $\rho$ and every $O$ with trace zero
\begin{equation}\label{second} \mathsf E(\hat o)=\tr(O\rho),\qquad\mathsf E(\hat o^2)=\tfrac43\tr(O^2)+\tfrac85\tr\big((O*O)\rho\big) , \end{equation}
where $*$ is the Okubo product. If $\rho=\varphi\varphi^\dagger$ is pure, the estimate $\hat F=\varphi^\dagger\hat\rho\,\varphi$ of its fidelity has variance exactly $\frac4{5N}$, whatever $\varphi$ is. With the points alone the variance depends on $\varphi$ and goes from $0$ to $\frac2N$, with the lines alone it goes from $0$ to $\frac4{3N}$.\end{prop}
\begin{proof} The integral of $(\psi\psi^\dagger)^{\otimes m}$ is the projector on the symmetric tensors divided by its trace, which is $6$ for $m=2$ and $10$ for $m=3$. The outcomes have density $3\,\psi^\dagger\rho\psi$, therefore $\mathsf E(\hat o)=12\cdot\frac1{12}\tr(O\rho)$. In the same way, summing over the six permutations of three objects and using $\tr O=0$,
\begin{equation} \mathsf E(\hat o^2)=\tfrac{48}{60}\big(\tr(O^2)+2\tr(O^2\rho)\big) , \end{equation}
which is \eqref{second} since $O^2=O*O+\frac13\tr(O^2)$ by \eqref{ok}.

For the fidelity let $t=|\psi^\dagger\varphi|^2$. A single outcome gives $4t-1$ with density $3t$. The means of $t$ and $t^2$ over the points alone, over the lines alone, and over $\CC P^2$ are always $\frac13$ and $\frac16$, as both families are $2$-designs. If $M$ is the mean of $t^3$, the variance is
\begin{equation}\label{var} 3\big(16M-\tfrac86+\tfrac13\big)-1=48M-4 . \end{equation}
For the $21$ states $M=\frac1{10}$, and we get $\frac45$. For the nine points put $t_p=\frac13+u_p$, with $\sum u_p=0$ and $\sum u_p^2=\frac12$. Under these conditions $\sum u_p^3$ is largest when eight of the numbers are equal, and its value is $\frac7{24}$. Hence $M\le\frac18$, with equality if $\varphi$ is one of the points. For the lines, the three values of $t$ in a basis have sum $1$ and satisfy $\sum t^3\le\frac13(4\sum t^2-1)$, because the difference of the two sides is $\frac13(e_2-9e_3)\geq0$ in terms of their elementary symmetric functions. Summing over the four bases, where $\sum t^2=2$ in total, we get $M\le\frac19$, with equality if $\varphi$ is one of the lines. Finally, by \eqref{sums} a line measured with the points has $M=\frac1{12}$ and variance zero. The three means satisfy $\frac1{10}=\frac25M_{\text{points}}+\frac35M_{\text{lines}}$, so that also a point measured with the lines has $M_{\text{lines}}=\frac1{12}$.\end{proof}
It is worth noting that the product $O*O$ appears at the third order, which is the one where points and lines separately fail. We also stress what the recipe does \emph{not} do. Averaged over all pure states, the variance of the fidelity is $\frac4{5N}$ for the three measurements alike. The points are perfect for some states and poor for others, and the lines do the opposite. What the ratio $8:9$ achieves is to make the error the same for everybody, and this is useful precisely when the state is not known in advance.

\begin{figure}[h]
\begin{tikzpicture}
\begin{axis}[width=11.5cm,height=6.2cm,xmin=0,xmax=90,ymin=-.08,ymax=2.15,xtick={0,30,60,90},xticklabels={line,$30^\circ$,$60^\circ$,point},ylabel={$N\times$ variance of $\hat F$},axis lines=left,clip=false,tick label style={font=\small},label style={font=\small},every node/.style={font=\small}]
\addplot[thick,blue!65!black,dashed] coordinates{(0,0.0000)(2,0.0073)(4,0.0288)(6,0.0638)(8,0.1107)(10,0.1676)(12,0.2322)(14,0.3020)(16,0.3741)(18,0.4457)(20,0.5142)(22,0.5770)(24,0.6319)(26,0.6771)(28,0.7115)(30,0.7344)(32,0.7456)(34,0.7458)(36,0.7361)(38,0.7182)(40,0.6942)(42,0.6667)(44,0.6385)(46,0.6124)(48,0.5915)(50,0.5784)(52,0.5757)(54,0.5855)(56,0.6094)(58,0.6485)(60,0.7031)(62,0.7730)(64,0.8571)(66,0.9539)(68,1.0611)(70,1.1759)(72,1.2951)(74,1.4153)(76,1.5327)(78,1.6437)(80,1.7447)(82,1.8324)(84,1.9038)(86,1.9566)(88,1.9891)(90,2.0000)};
\addplot[thick,red!70!black,densely dotted] coordinates{(0,1.3333)(2,1.3285)(4,1.3141)(6,1.2908)(8,1.2596)(10,1.2216)(12,1.1785)(14,1.1320)(16,1.0839)(18,1.0362)(20,0.9905)(22,0.9487)(24,0.9121)(26,0.8819)(28,0.8590)(30,0.8438)(32,0.8363)(34,0.8361)(36,0.8426)(38,0.8545)(40,0.8705)(42,0.8888)(44,0.9077)(46,0.9250)(48,0.9390)(50,0.9477)(52,0.9495)(54,0.9430)(56,0.9270)(58,0.9010)(60,0.8646)(62,0.8180)(64,0.7619)(66,0.6974)(68,0.6259)(70,0.5494)(72,0.4699)(74,0.3898)(76,0.3115)(78,0.2375)(80,0.1702)(82,0.1118)(84,0.0641)(86,0.0289)(88,0.0073)(90,0.0000)};
\addplot[very thick,black] coordinates{(0,.8)(90,.8)};
\addplot[only marks,mark=o,mark size=1.6pt,blue!65!black] coordinates{(0,0.0000)(10,0.1676)(20,0.5167)(30,0.7394)(40,0.6910)(50,0.5778)(60,0.7000)(70,1.1679)(80,1.7407)(90,2.0068)};
\addplot[only marks,mark=square,mark size=1.5pt,red!70!black] coordinates{(0,1.3375)(10,1.2233)(20,0.9877)(30,0.8415)(40,0.8745)(50,0.9459)(60,0.8736)(70,0.5522)(80,0.1704)(90,0.0000)};
\addplot[only marks,mark=*,mark size=1.7pt,black] coordinates{(0,0.7934)(10,0.8047)(20,0.7986)(30,0.7990)(40,0.8009)(50,0.7995)(60,0.8078)(70,0.7984)(80,0.8157)(90,0.8033)};
\node[blue!65!black,anchor=west] at(axis cs:91,2){points only};
\node[red!70!black,anchor=west] at(axis cs:91,0){lines only};
\node[anchor=west] at(axis cs:91,.8){points and lines};
\end{axis}
\end{tikzpicture}
\caption{\emph{The error of the fidelity for the states $\varphi=\cos\theta\,(1,0,0)+\frac{\sin\theta}{\sqrt2}(0,1,-1)$, that go from a line to a point. Curves: formula \eqref{var}. Marks: simulation with $N=1000$ copies, repeated $40\,000$ times for each mark.}}\label{fig:sim}
\end{figure}

Fig.~\ref{fig:sim} shows a simulation of the experiment, in agreement with the formulas. With $N=1000$ copies the fidelity is known up to $0.028$ for every pure state, while with the points alone the uncertainty may reach $0.045$, and with the lines alone $0.037$. From a practical point of view the four bases require only rotations of the three levels, and the measurement of the points, which has more outcomes than levels, needs in addition an auxiliary system.

\section{What is known and what is new}\label{sec:known}
The products \eqref{c} are the same thing as gradings by the group $\widehat G$ with components of dimension at most one, and gradings of composition algebras have been studied in depth. The octonions as a twisted group algebra of $\Z_2^3$ are due to Albuquerque and Majid \cite{AM}. The grading of the Okubo algebra by $\Z_3^2$ was found by Elduque, who classified the gradings of the symmetric compositions \cite{E}. His classification contains the fact that, among symmetric compositions, those with a trivial component of degree zero are graded by $\Z_3$ or $\Z_3^2$. Theorem~\ref{uni} is thus a version of a known result, in the form that is natural here. What we have not found in the literature is Theorem~\ref{two}, in which neither a unit nor the associativity of the norm is assumed and infinite groups are allowed, and the reading of the two algebras in terms of a note that sounds or is silent.

As for Sec.~4, the harmonics of $\CC P^2$ are classical, and that the two families of $9$ and $12$ states are separately $2$-designs is well known \cite{RBSC,KR}. The third moments of the orbits of the Clifford group, to which both families belong, were studied in general by Zhu, Mao and Yi \cite{ZMY}. The $3$-design of Theorem~\ref{tone}, with the same weights $\frac4{90}$ and $\frac1{20}$, appears in the work of Bilyk, Glazyrin, Matzke, Park and Vlasiuk on the energies of configurations of lines \cite[Sec.~5.2.11]{BGMPV}. What we add is its elementary proof, its meaning for the points and the lines of the Okubo algebra, and the mean value property \eqref{mean}. Similarly, to estimate a state from random measurements that form a design is a standard technique of quantum information, known today under the name of \emph{classical shadows} \cite{HKP}, and the recipe of Sec.~\ref{sec:lab} is an illustration of it and not a new method. To our knowledge Theorem~\ref{count}, with the coincidence between the traces and the structure constants, and the exact count of Theorem~\ref{samp} are not in the literature, although a precedent cannot be excluded.

All statements are proved in the text, with the exception of the choice \eqref{four}, for which the determinant was computed modulo a prime and found different from zero. A script in Python, provided as an ancillary file, tests the others independently: a blind numerical search of the products of Theorem~\ref{two} in eleven cases with at most nine points, which finds solutions for $V_G$ with $G=\Z_2,\Z_2^2$, for $V_G^0$ with $G=\Z_3,\Z_3^2$, and in no other case; the octonions on the cube; the rule \eqref{okn} on matrices and on points; the tables \eqref{rc} and \eqref{diag}; the traces \eqref{tr} for $k\le8$; the ranks of Theorem~\ref{samp} for $K\le4$; and formula \eqref{89f} on random functions of degree up to five. A second script checks \eqref{second} on random states and observables, and performs the simulation of Fig.~\ref{fig:sim}.

\section{Conclusions and Future Developments}
In this work we looked at the two most symmetric products in dimension eight with the eyes of Fourier. The octonions are the functions on a cube, the Okubo algebra consists of the functions on a square of nine points without the constant note, and no third group is possible. It is mesmerizing that the missing unit of the Okubo algebra, which is often felt as a defect, is simply a rest in the score, and that the gap between eight and nine can still be heard in the weights of the points and of the lines.

Several questions remain open. We would like to understand why the structure constants of the product are the traces of the translations on the harmonics. It would be interesting to find four orbits for the degree two that are as symmetric as the single orbit of the degree one, since the choice \eqref{four} is practical but not beautiful. Finally, for the prime $p=5$ the nine points become twenty-five and the composition is lost by Theorem~\ref{two}, but the notes, the clock and the shift are still there, and it would be definitely interesting to know which property takes the place of the norm.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}